\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,tikz}
\usepackage[hmargin=1in,top=.9in,bottom=.9in]{geometry}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdftitle={A counterexample to the Erdős–Simonovits conjecture on short odd cycles},pdfauthor={Yuanpei Wang and Xiamiao Zhao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}

\DeclareMathOperator{\ex}{ex}
\newcommand{\F}{\mathcal F}
\newcommand{\Og}{\mathcal O_g}
\tikzset{graph edge/.style={line width=.6pt},vertex/.style={circle,fill,inner sep=1.35pt}}
\title{A counterexample to the Erd\H{o}s--Simonovits conjecture on short odd cycles}
\author{Yuanpei Wang\thanks{\raggedright Department of Mathematics, Shanghai University, Shanghai 200444, P.R. China. Email: \href{mailto:boyuan@shu.edu.cn}{\texttt{boyuan@shu.edu.cn}}.}
\qquad Xiamiao Zhao\thanks{\raggedright Department of Mathematical Sciences, Tsinghua University, Beijing 100084, P.R. China. Email: \href{mailto:zxm23@mails.tsinghua.edu.cn}{\texttt{zxm23@mails.tsinghua.edu.cn}}.}}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
  \let\footnote\thanks
  {\LARGE\@title\par}\vspace{1em}
  {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
  \end{center}\vspace{.4em}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
Erd\H{o}s and Simonovits conjectured in 1982 that, for graphs avoiding a fixed finite family, forbidding all odd cycles up to some fixed length gives asymptotically the same maximum number of edges as requiring the graph to be bipartite. We disprove this conjecture with a family \(\F\) of four bipartite graphs. The maximum number of edges in an \(n\)-vertex bipartite graph avoiding \(\F\) is \(2n+O(1)\). For each fixed odd \(g\ge3\), we construct \(n\)-vertex graphs avoiding \(\F\) and all odd cycles of length at most \(g\) with at least \((2+c_g)n\) edges for all sufficiently large \(n\), where \(c_g>0\) depends only on \(g\). We also prove that the conjecture holds when every forbidden graph is connected and the bipartite extremal number grows linearly.
\end{abstract}

\section{Introduction}
All graphs are finite and simple, and copies are ordinary subgraphs. For a graph \(G\), let \(v(G)\) and \(e(G)\) denote its numbers of vertices and edges. For a finite family \(\mathcal L\) of graphs, let \(\ex(n,\mathcal L)\) be the maximum number of edges in an \(n\)-vertex graph containing no member of \(\mathcal L\) as a subgraph. Write \(z(n,\mathcal L)\) for the same maximum over bipartite graphs on \(n\) vertices in total. Since every graph has a bipartite subgraph with at least half of its edges,
\[
  z(n,\mathcal L)\le \ex(n,\mathcal L)\le 2z(n,\mathcal L).
\]
The choice of odd cycles can affect the leading term. For example, Erd\H{o}s Problem~573 asks whether \(\ex(n,\{C_3,C_4\})\sim z(n,C_4)\), where \(z(n,C_4)=z(n,\{C_4\})\sim(n/2)^{3/2}\) \cite{ES,MaYang}. Ma and Yang \cite{MaYang} showed that there is an absolute constant \(c>0\) such that
\[
  \ex(n,\{C_3,C_4\})\ge z(n,C_4)+cn^{5/4}\qquad(n\ge7).
\]
This lower bound gives an additive gain. Howe, Huffman, Kohlmeyer and Kruer \cite{HHKK} report a sequence of \(\{C_3,C_4\}\)-free graphs \(G\) for which \(e(G)/(v(G)/2)^{3/2}\) tends to \(1.000045214\ldots\). Forbidding \(C_5\) as well changes the answer. Indeed, Erd\H{o}s and Simonovits \cite{ES} proved that \(\ex(n,\{C_4,C_5\})\sim z(n,C_4)\). Since every bipartite graph is triangle-free, it follows that \(\ex(n,\{C_3,C_4,C_5\})\sim z(n,C_4)\).

A bipartite graph avoids every odd cycle. Given a forbidden family, does forbidding all odd cycles of length at most \(g\) recover the bipartite extremal number to first order for some fixed \(g\)? For odd \(g\ge3\), put \(\Og=\{C_3,C_5,\ldots,C_g\}\). Erd\H{o}s and Simonovits \cite{ES} proposed the following conjecture. The version for families of bipartite graphs also appears in the survey of F\"uredi and Simonovits \cite{FS}.
\begin{conjecture}\label{conj:es}
For every finite family \(\mathcal L\) of graphs there is an odd integer \(g\ge3\) such that, as \(n\to\infty\),
\[
 \ex(n,\mathcal L\cup\Og)=(1+o(1))\,z(n,\mathcal L).
\]
\end{conjecture}
Erd\H{o}s and Simonovits \cite{ES} also asked whether some single member of a finite forbidden family determines its extremal number up to a constant factor (Erd\H{o}s Problem~180). OpenAI \cite{OpenAI} constructed a finite family \(\mathcal A\) of connected bipartite graphs, each containing a cycle, such that \(\ex(n,\mathcal A)=o(\ex(n,\{F\}))\) for every \(F\in\mathcal A\). Conjecture~\ref{conj:es} keeps the family fixed and compares two restrictions on the host graph.

For several families, forbidding a single odd cycle suffices. Let \(\mathcal E_\ell=\{C_4,C_6,\ldots,C_{2\ell}\}\). Keevash, Sudakov and Verstra\"ete \cite{KSV} proved that for \(\ell\in\{2,3,5\}\) and every fixed odd \(k>2\ell\),
\(\ex(n,\mathcal E_\ell\cup\{C_k\})\sim z(n,\mathcal E_\ell)\).
Allen, Keevash, Sudakov and Verstra\"ete \cite{AKSV} proved the corresponding result for \(K_{2,t}\) with \(t\ge2\), and for \(K_{3,3}\), for every fixed odd \(k\ge5\). They also gave a general result for families satisfying a smoothness condition on the extremal numbers for prescribed part sizes. Jiang, Longbrake and Ma \cite{JLM} weakened this condition and proved bipartiteness itself under a minimum-degree hypothesis. These results concern families with superlinear bipartite extremal numbers. Conjecture~\ref{conj:es} also includes families whose bipartite extremal number grows linearly. At this scale, an extra edge on each of linearly many disjoint sets of vertices can change the leading coefficient.

We now specify the four forbidden graphs. Let \(S=K_{1,5}\), and let \(T\) consist of three paths of length five with a common endpoint and otherwise disjoint vertex sets. Lengths count edges. We call the common endpoint the centre of \(T\). Let \(D\) be the tree obtained by joining the midpoint of a ten-edge path to the centre of a disjoint \(K_{1,4}\). For \(i\in\{4,6\}\), let \(A_i\) be obtained from \(C_i\) by attaching three new leaves to the same vertex. Write \(S\sqcup T\) for the vertex-disjoint union of \(S\) and \(T\).

\begin{theorem}\label{thm:main}
For \(\F=\{A_4,A_6,D,S\sqcup T\}\), we have \(z(n,\F)=2n+O(1)\). For every fixed odd \(g\ge3\),
\[
 \liminf_{n\to\infty}\frac{\ex(n,\F\cup\Og)}{z(n,\F)}
 \ge 1+\frac{1}{16\lceil g/4\rceil}.
\]
\end{theorem}
Thus no fixed odd \(g\) gives the asymptotic equality in Conjecture~\ref{conj:es} for this family. Its only disconnected member is \(S\sqcup T\). The next proposition shows why a disconnected member is needed here.

\begin{proposition}\label{prop:connected}
Let \(\mathcal L\) be a nonempty finite family of connected bipartite graphs, each with at least one edge. If \(z(n,\mathcal L)=\Theta(n)\), then \(\ex(n,\mathcal L\cup\Og)\sim z(n,\mathcal L)\) for some fixed odd \(g\ge3\).
\end{proposition}

\section{A construction of large odd girth}\label{sec:construction}
The four forbidden graphs are shown in Figure~\ref{fig:family}. Each contains a vertex of degree five.
\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,graph edge]
\foreach \len/\cx in {4/0,6/6} {
  \begin{scope}[shift={(\cx,0)}]
  \foreach \i in {1,...,\len} {\coordinate (v\i) at ({360*(\i-1)/\len}:.78);}
  \draw (v1) \foreach \i in {2,...,\len}{--(v\i)} --cycle;
  \foreach \i in {1,...,\len} {\node[vertex] at (v\i) {};}
  \foreach \a in {-45,0,45} {\draw (v1)--++(\a:.63) node[vertex]{};}
  \node at (.25,-1.08) {$A_{\len}$};
  \end{scope}
}
\begin{scope}[shift={(.25,-3.03)}]
\foreach \i in {-5,...,5} {\node[vertex] (v\i) at ({.34*\i},0) {};}
\foreach \i [evaluate=\i as \j using int(\i+1)] in {-5,...,4}{\draw (v\i)--(v\j);}
\draw (v0)--(0,.53) node[vertex] (s) {};
\foreach \a in {20,67,113,160}{\draw (s)--++(\a:.57) node[vertex]{};}
\node at (0,-.47) {$D$};
\end{scope}
\begin{scope}[shift={(6.25,-2.55)}]
\node[vertex] (sroot) at (-1.39,0) {};
\foreach \a in {0,72,...,288}{\draw (sroot)--++(\a:.48) node[vertex]{};}
\node[vertex] (troot) at (.55,0) {};
\foreach \a in {0,132,228}{
 \draw (troot)--++(\a:1.06);
 \foreach \i in {1,...,5}{\path (troot) ++(\a:{.212*\i}) node[vertex]{};}
}
\node at (0,-.95) {$S\sqcup T$};
\end{scope}
\end{tikzpicture}
\caption{The four members of \(\F\). The dots on each arm of \(T\) mark the five vertices after its centre.}\label{fig:family}
\end{figure}

Fix a positive integer \(k\). Let \(Q=K_{4,4}-ab\), where \(ab\) is an edge. Its endpoints have degree three, and all other vertices have degree four. The vertices \(a\) and \(b\) lie in opposite parts and have distance three in \(Q\).

Take \(k\) disjoint copies \(Q_1,\ldots,Q_k\) with corresponding vertices \(a_i,b_i\). Add the edges \(b_i a_{i+1}\) for \(1\le i<k\) to obtain a chain. Take \(t\ge1\) disjoint chains, add a single vertex \(h\), and in each chain join \(h\) to \(a_1\) and \(b_k\). Denote this graph by \(G_{k,t}\). Each chain uses \(8k\) vertices. Its \(k\) copies of \(Q\) contribute \(15k\) edges, and it has \(k-1\) joining edges and two edges to \(h\). Consequently
\[
  v(G_{k,t})=8kt+1,\qquad e(G_{k,t})=(16k+1)t.
\]
Each of the two vertices of degree three in each copy of \(Q\) receives exactly one new edge. Thus every vertex other than \(h\) has degree four.

Figure~\ref{fig:chain} shows how a single chain is attached to \(h\).
\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,graph edge]
\begin{scope}[shift={(-1.05,-.16)}]
\foreach \i in {0,...,3}{
 \coordinate (l\i) at (0,{.36*(1.5-\i)});
 \coordinate (r\i) at (1.2,{.36*(1.5-\i)});
}
\foreach \i in {0,...,3}{\foreach \j in {0,...,3}{
 \ifnum\numexpr\i+\j\relax>0\draw[black!65,line width=.45pt] (l\i)--(r\j);\fi}}
\foreach \i in {0,...,3}{\node[vertex] at (l\i) {};\node[vertex] at (r\i) {};}
\node[above] at (l0) {$a$};\node[above] at (r0) {$b$};
\node[below] at (.6,-.69) {$Q$};
\end{scope}
\begin{scope}[shift={(1.3,0)}]
\foreach \i in {1,2,3}{
\coordinate (a\i) at ({2.15*(\i-1)},-.25);
\coordinate (b\i) at ({2.15*(\i-1)+1.33},-.25);
\draw[rounded corners=2pt,black!55] ({2.15*(\i-1)},-.55) rectangle ({2.15*(\i-1)+1.33},.05);
\node at ({2.15*(\i-1)+.665},-.25) {$Q_{\i}$};
\node[vertex,label=below:$a_{\i}$] at (a\i) {};
\node[vertex,label=below:$b_{\i}$] at (b\i) {};
}
\draw (b1)--(a2);\draw (b2)--(a3);
\node[vertex,label=above:$h$] (h) at (2.815,.78) {};
\draw (h) to[out=173,in=147] (a1);
\draw (h) to[out=7,in=33] (b3);
\end{scope}
\end{tikzpicture}
\caption{The graph \(Q=K_{4,4}-ab\) and a chain of three copies joined to \(h\). In the chain each rectangle represents one copy of \(Q\).}\label{fig:chain}
\end{figure}

\begin{lemma}\label{lem:odd}
The shortest odd cycle of \(G_{k,t}\) has length \(4k+1\), and \(G_{k,t}\) is \(\F\)-free.
\end{lemma}
\begin{proof}
A cycle avoiding \(h\) lies in one copy of \(Q\), since the edges between consecutive copies are bridges in \(G_{k,t}-h\). Such a cycle is even. A cycle containing \(h\) must use the two edges from \(h\) to a single chain. It uses all \(k-1\) joining edges and an \(a_i\)--\(b_i\) path inside each \(Q_i\). Each such path has odd length at least three. Thus the whole cycle is odd, with length at least \(2+(k-1)+3k=4k+1\). Taking a three-edge path in each \(Q_i\) gives equality. Since only \(h\) can have degree at least five and no even cycle contains \(h\), both \(A_4\) and \(A_6\) are absent.

Consider three paths starting at a vertex \(x\ne h\) and meeting pairwise only at \(x\). Let \(Q_i\) be the copy of \(Q\) containing \(x\). At most two of the paths can leave \(Q_i\), because exactly two edges join it to the rest of the graph. If two leave, follow each path up to the vertex from which it first leaves \(Q_i\). These endpoints are distinct, so they are \(a_i\) and \(b_i\). Together these portions give a path inside \(Q_i\) between \(a_i\) and \(b_i\), including when one initial portion consists only of \(x\). This uses at least four vertices. A third path staying in \(Q_i\) can therefore use at most four new vertices after \(x\). Also, two paths of length five staying inside \(Q_i\) and meeting only at \(x\) would require eleven vertices, whereas \(v(Q_i)=8\).

These counts rule out a copy of \(T\) centred at \(x\). If at most one arm leaves, two five-edge arms stay. If two leave, the third arm cannot reach length five. Thus every copy of \(T\) contains \(h\) as its centre. Every copy of \(S\) must also be centred at \(h\), excluding \(S\sqcup T\).

Finally, in a copy of \(D\), the centre of its four-leaf star has degree five and must map to \(h\). The midpoint of its ten-edge path maps to a vertex \(x\ne h\). Let \(Q_i\) contain \(x\). The two five-edge arms and the edge \(xh\) meet only at \(x\). Since \(xh\) leaves \(Q_i\), at most one long arm can also leave. If neither does, they require eleven vertices in \(Q_i\). If one does, that arm and \(xh\) together use at least four vertices of \(Q_i\), leaving at most four new vertices for the other arm. Both cases are impossible.
\end{proof}

Given a fixed odd \(g\ge3\), put \(k=\lceil g/4\rceil\). Then \(4k+1>g\). For all sufficiently large \(n\), take \(t=\lfloor(n-1)/(8k)\rfloor\) and add isolated vertices. Adding isolated vertices creates no forbidden copy, since every vertex of each forbidden graph has positive degree. Lemma~\ref{lem:odd} gives
\[
 \ex(n,\F\cup\Og)\ge (16k+1)\left\lfloor\frac{n-1}{8k}\right\rfloor
 =\left(2+\frac1{8k}\right)n-O_g(1).
\]
The implicit constant depends only on \(g\). For fixed \(k\), the extra edge contributed by each chain accounts for the term \(n/(8k)\).

\section{The bipartite bound and connected families}
For the upper bound we first control the neighbours of one vertex \(h\). If \(h\) has degree at least five in a bipartite graph \(H\) avoiding \(A_4,A_6\), then no cycle of length four or six contains \(h\). Otherwise, choose a shortest such cycle through \(h\). A chord from \(h\) would give a shorter such cycle. Hence at most two neighbours of \(h\) lie on the chosen cycle, and three neighbours outside it give a copy of \(A_4\) or \(A_6\). In particular, any two distinct neighbours of \(h\) in the same component of \(H-h\) have distance at least six there. A shorter path would have even length two or four and would close through \(h\) to one of the excluded cycles.

We also use the following observation about paths. In a bipartite graph \(H\) of minimum degree at least three, a path of length at most four can be extended at its last vertex. At most two earlier vertices lie in the colour class opposite that vertex. In particular, for each \(y\in N_H(h)\) there is a five-edge path from \(h\) starting with \(hy\). After leaving \(h\) the path stays in the component of \(H-h\) containing \(y\).

\begin{lemma}\label{lem:two}
Let \(H\) be a bipartite graph of minimum degree at least three containing none of \(A_4,A_6,D\). Suppose \(d_H(h)\ge5\) and \(H-h\) contains no \(T\). Each component of \(H-h\) contains at most two neighbours of \(h\).
\end{lemma}
\begin{proof}
Put \(R=H-h\) and \(M=N_H(h)\). Distinct vertices of \(M\) in the same component of \(R\) have distance at least six. If two five-edge paths in \(R\) met only at their common initial vertex \(m\in M\), neither would meet another vertex of \(M\). Their union would be a ten-edge path with midpoint \(m\). Adding \(mh\) and edges from \(h\) to four vertices of \(M\setminus\{m\}\) would give \(D\). In particular, no simple path in \(R\) contains three vertices of \(M\). Otherwise the five edges on each side of the middle vertex already give two such paths, since the other two vertices are each at distance at least six from it.

Suppose a component contains distinct \(m_1,m_2,m_3\in M\). Choose a tree \(Y\) in \(R\) with the fewest edges among those containing these three vertices. Every leaf must be one of the \(m_i\), since any other leaf could be deleted. The tree is not a path, so it has three leaves. Since \(\sum_{v\in V(Y)}(d_Y(v)-2)=-2\), it has a unique vertex \(x\) of degree three, and all other nonleaves have degree two. Write \(P_i\) for the \(x\)--\(m_i\) path in \(Y\) and \(r_i\) for its length. These paths meet only at \(x\). Since the tree path from \(m_i\) to \(m_j\) has length \(r_i+r_j\), we have \(r_i+r_j\ge6\) for \(i\ne j\).

Whenever \(r_i<5\), extend \(P_i\) past \(m_i\) to a simple path of length five in \(R\). Make these choices separately, requiring each path only to avoid its own previously used vertices. For the first step, \(m_i\) has at least two neighbours in \(R\), and only its predecessor lies on \(P_i\). An edge to an earlier vertex of \(P_i\) would replace a subpath of length at least two by a single edge, giving a smaller tree through all three \(m_j\). At any later step, the current endpoint \(w\ne m_i\) is at distance at most \(4-r_i\le3\) from \(m_i\). Hence \(w\notin M\) and \(d_R(w)=d_H(w)\ge3\). The current path has length at most four, so at least one neighbour of \(w\) is still unused. Denote the added segment from \(m_i\) by \(E_i\). It has length \(5-r_i\).

First suppose \(E_i\) meets an original arm other than \(P_i\). Let \(u\in P_j\) be its first such vertex when traversed from \(m_i\). Then \(u\ne x\), since the extension of \(P_i\) avoids all earlier vertices of that path. Let \(k\) be the third index. Starting at \(m_k\), follow \(P_k\) to \(x\), then \(P_i\) to \(m_i\), then \(E_i\) to \(u\), and finally \(P_j\) from \(u\) towards \(m_j\). The path is simple because the interior of the added segment up to \(u\) avoids \(Y\), and the last portion of \(P_j\) avoids \(x\). This also covers \(u=m_j\), when the last portion has length zero. The path contains three vertices of \(M\), a contradiction.

It remains to compare two added segments \(E_i,E_j\). If they met, their portions up to a common vertex would give a walk from \(m_i\) to \(m_j\) of length at most
\[
 (5-r_i)+(5-r_j)=10-(r_i+r_j)\le4.
\]
This contradicts their distance of at least six in \(R\). Thus all extended paths still meet only at \(x\). On each original arm already of length at least five, keep its first five edges from \(x\). Together with the extended arms these paths give \(T\) in \(R\), a contradiction.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Every four-regular bipartite graph is \(\F\)-free. For \(m=\lfloor n/2\rfloor\ge4\), take two copies of \(\mathbb Z/m\mathbb Z\) as the parts and join \(i\) in the first part to \(i,i+1,i+2,i+3\) in the second. Each vertex has four distinct neighbours. Adding an isolated vertex when \(n\) is odd gives \(z(n,\F)\ge4\lfloor n/2\rfloor\).

Let \(G\) be an \(n\)-vertex bipartite \(\F\)-free graph. Delete vertices of current degree at most two until the remaining graph \(H\) has minimum degree at least three or is empty. This deletes at most \(2(n-v(H))\) edges. An empty remainder already gives \(e(G)\le2n\).

Suppose first that \(H\) contains no \(T\). If some \(h\) has degree at least five, Lemma~\ref{lem:two} gives at least three components of \(H-h\) that contain a neighbour of \(h\). Start a path from \(h\) into each of three such components. The path extension observation gives three five-edge paths that meet only at \(h\), a contradiction. Hence \(\Delta(H)\le4\) and \(e(H)\le2v(H)\).

Now suppose that \(H\) contains \(T\). If \(\Delta(H)\le7\), delete the sixteen vertices of one copy of \(T\). This deletes at most \(7\cdot16\) edges. The remaining graph has maximum degree at most four, since it cannot contain an \(S\) disjoint from that copy of \(T\). Thus \(e(H)\le 7\cdot16+2(v(H)-16)=2v(H)+80\).

It remains to consider a vertex \(h\) of degree at least eight. Put \(R=H-h\) and \(M=N_H(h)\). Each five-edge arm of a copy of \(T\) in \(R\) would contain at most one vertex of \(M\), by their distance bound. At most three vertices of \(M\) would occur in the whole copy. The vertex \(h\) and five of its remaining neighbours would then form a disjoint \(S\). Thus \(R\) contains no \(T\), and Lemma~\ref{lem:two} applies. At least four distinct components of \(R\) meet \(M\).

We claim that every vertex other than \(h\) has degree at most four in \(H\). If a component of \(R\) contains \(S\), at least three other components meet \(M\). Five-edge paths from \(h\) into three of them give a \(T\) disjoint from this \(S\). Thus \(\Delta(R)\le4\). If some \(m\in M\) has degree four in \(R\), take five-edge paths from \(h\) into two other components meeting \(M\). Together they form a ten-edge path with midpoint \(h\). Add \(hm\) and the four edges from \(m\) to its neighbours in \(R\). The four leaves lie in the component of \(m\) and are disjoint from the ten-edge path, giving \(D\). This proves the claim.

Let \(C\) be a component of \(R\), let \(s=|V(C)\cap M|\le2\), and colour \(H\) with \(h\) white. Write \(B,W\) for the black and white vertices of \(C\). All \(s\) neighbours of \(h\) in \(C\) belong to \(B\). Counting at the two colour classes using the degree bound just proved gives
\[
 e(C)+s=\sum_{v\in B}d_H(v)\le4|B|,
 \qquad
 e(C)=\sum_{v\in W}d_H(v)\le4|W|.
\]
If \(|B|\le |W|\), the first inequality gives \(e(C)+s\le4|B|\le2v(C)\). If \(|B|>|W|\), then \(|B|\ge |W|+1\), so the second gives
\[
 e(C)+s\le 4|W|+2\le 2(|W|+|B|)=2v(C).
\]
Every edge of \(H\) is either internal to one component of \(H-h\) or joins \(h\) to that component. Summing the bound for \(e(C)+s\) therefore gives \(e(H)\le2(v(H)-1)\).

Restoring the deleted vertices gives \(e(G)\le2n+O(1)\) in all cases. Together with the four-regular construction, this proves \(z(n,\F)=2n+O(1)\). Dividing the lower bound in Section~\ref{sec:construction} by \(2n+O(1)\) yields the stated ratio.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:connected}]
Take an odd \(g\ge3\) at least as large as the maximum order of any member of \(\mathcal L\). For an \((\mathcal L\cup\Og)\)-free graph \(G\), its bipartite double cover has vertex set \(V(G)\times\{0,1\}\) and edges \((u,0)(v,1),(u,1)(v,0)\) for every \(uv\in E(G)\). If a copy of \(F\in\mathcal L\) in the cover projects injectively into \(G\), it gives a copy of \(F\) in \(G\). Otherwise it contains the two vertices over some \(u\in V(G)\). Since \(F\) is connected, there is a path between them in the copy. This path has odd length at most \(v(F)-1\), and its projection is an odd closed walk. Every odd closed walk contains an odd cycle of no greater length (split the walk at a repeated vertex until a cycle remains). This contradicts the choice of \(G\). Hence the cover is \(\mathcal L\)-free. It has twice as many vertices and twice as many edges as \(G\), so
\[
 z(n,\mathcal L)\le \ex(n,\mathcal L\cup\Og)\le\tfrac12 z(2n,\mathcal L).
\]

Disjoint unions of \(\mathcal L\)-free graphs are \(\mathcal L\)-free by connectedness. For fixed \(m\), take \(\lfloor n/m\rfloor\) copies of an extremal bipartite graph of order \(m\) and add isolated vertices. We obtain \(\liminf_{n\to\infty}z(n,\mathcal L)/n\ge z(m,\mathcal L)/m\). Taking the supremum over \(m\) shows that \(z(n,\mathcal L)/n\) has a limit, positive and finite by the assumption. The two bounds in the display are therefore asymptotic.
\end{proof}
In our construction each chain contributes one extra edge. For fixed \(g\) these edges change the leading term because \(z(n,\F)\) is linear in \(n\). When \(z(n,\mathcal L)/n\to\infty\), even a change of \(O(n)\) edges leaves the leading term unchanged. In view of the results for even cycles and complete bipartite graphs discussed in the introduction, we conjecture that the following part of the Erd\H{o}s--Simonovits conjecture holds.

\begin{conjecture}\label{conj:superlinear}
Let \(\mathcal L\) be a nonempty finite family of bipartite graphs, allowing disconnected members. If \(z(n,\mathcal L)/n\to\infty\), then there is an odd integer \(g\ge3\), depending only on \(\mathcal L\), such that
\[
 \ex(n,\mathcal L\cup\Og)\sim z(n,\mathcal L)\qquad(n\to\infty).
\]
\end{conjecture}

It suffices to prove Conjecture~\ref{conj:superlinear} for families of connected graphs. To see this, first discard isolated vertices from the forbidden graphs. This preserves containment on any host of order at least \(\max_{F\in\mathcal L}v(F)\). The superlinear hypothesis excludes edgeless members. Form a family \(\mathcal C\) by choosing one component from each \(F\in\mathcal L\). There are only finitely many such choices, and \(z(n,\mathcal C)\le z(n,\mathcal L)\) for each one. The disjoint-union argument in the proof of Proposition~\ref{prop:connected} shows that \(z(n,\mathcal C)/n\) has a limit, possibly infinite. If the limit is finite, \(\ex(n,\mathcal C)\le2z(n,\mathcal C)=O(n)\). For each choice with infinite limit, assume the connected case and take the odd integer it supplies. Choose an odd \(g\ge3\) at least as large as all these integers.

Now let \(G\) be an \(n\)-vertex graph avoiding \(\mathcal L\cup\Og\). For each \(F\in\mathcal L\) in turn, look for its components one at a time in the remaining graph, deleting the vertices of each copy found. Some component of \(F\) must be missing, since otherwise the disjoint copies would give \(F\) in \(G\). Record the first missing component and proceed to the next \(F\). In total we delete at most \(\sum_{F\in\mathcal L}v(F)\) vertices and hence \(O_{\mathcal L}(n)\) edges. The remaining graph avoids the family \(\mathcal C\) of recorded components and still avoids \(\Og\). Add isolated vertices to bring its order back to \(n\). If \(z(n,\mathcal C)=O(n)\), the remaining graph has \(O(n)\) edges. Otherwise it has at most \((1+o(1))z(n,\mathcal C)\le(1+o(1))z(n,\mathcal L)\) edges, with a uniform error since there are finitely many choices. The deleted edges contribute \(o(z(n,\mathcal L))\), which gives the desired upper bound. The reverse inequality follows by taking a bipartite graph.

\section*{Declaration of generative AI use}
The proof is due to OpenAI's GPT 6.2 Astra. We posed the question without suggesting any ideas for a proof. We subsequently worked through and simplified the generated argument, rewrote it in our own words with feedback from the model, and added further observations, explanations, and references. We take full responsibility for the contents of this paper.

\end{document}